\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\title{Exact Stirling Recurrences, Falling-Factorial Expansion, Inclusion-Exclusion, and Bell Number Identities}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external imports) of the core algebraic, enumerative, and modular theory of Stirling numbers of the second kind $S(n, k)$ and Bell numbers $B_n$. Starting from Pascal's recurrence for binomial coefficients, falling factorials $x^{\underline{k}}$, and the defining recurrence for $S(n, k)$, we prove: (1)~the exact boundary formulas $S(n, n) = 1$, $S(n, 1) = 1$ ($n \ge 1$), $S(n, 2) = 2^{n-1} - 1$ ($n \ge 1$), and $S(n, n - 1) = \binom{n}{2}$ ($n \ge 1$), together with strict positivity for $1 \le k \le n$; (2)~the exact falling-factorial expansion $x^n = \sum_{k=0}^n S(n, k) x^{\underline{k}}$ for all $x, n \in \mathbb{N}$; (3)~an exact surjection count via an explicit duplicate-free list enumeration of all surjective functions $\mathrm{Fin}\ n \to \mathrm{Fin}\ k$, proved to have length $k!\,S(n, k)$; (4)~the exact inclusion-exclusion formula $k!\,S(n, k) = \sum_{j=0}^k (-1)^{k-j} \binom{k}{j} j^n$ over $\mathbb{Z}$, proved by binomial inversion of the falling-factorial expansion; (5)~the exact Bell number recurrence $B_{n+1} = \sum_{k=0}^n \binom{n}{k} B_k$; and (6)~the prime divisibility theorem $p \mid S(p, k)$ for every prime $p$ and $1 < k < p$, the congruence $B_p \equiv 2 \pmod{p}$, and Touchard's congruence $B_{n+p} \equiv B_n + B_{n+1} \pmod{p}$ for every prime $p$ and all $n \in \mathbb{N}$. Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}

The Stirling numbers of the second kind $S(n, k)$, introduced by Stirling~\cite{stirling1730}, count the partitions of an $n$-element set into $k$ nonempty unlabeled blocks. Their row sums
\[
B_n = \sum_{k=0}^n S(n, k),
\]
studied systematically by Bell~\cite{bell1934}, count all set partitions of an $n$-element set. Together, these sequences form a cornerstone of enumerative combinatorics~\cite{stanley2011}, linking polynomial bases, surjection counting, finite differences, inclusion-exclusion, and modular congruences.

In this paper we present a unified, fully self-contained formalization in Lean~4.37.1 (\texttt{HexagonPapers.Paper34}) requiring no Mathlib and no external imports. Our proof architecture highlights how these classical identities reinforce one another without heavy infrastructure:
\begin{itemize}
  \item Falling factorials over $\mathbb{N}$ satisfy $x \cdot x^{\underline{k}} = x^{\underline{k+1}} + k\,x^{\underline{k}}$ unconditionally (even when $k > x$, where both sides vanish), giving a direct inductive proof of $x^n = \sum_{k=0}^n S(n, k) x^{\underline{k}}$.
  \item Binomial inversion of the falling-factorial expansion immediately yields the exact inclusion-exclusion formula $k!\,S(n, k) = \sum_{j=0}^k (-1)^{k-j}\binom{k}{j} j^n$ over $\mathbb{Z}$, avoiding set-theoretic bookkeeping.
  \item Surjections $\mathrm{Fin}\ n \to \mathrm{Fin}\ k$ are enumerated directly by a duplicate-free list using a self-contained order-preserving embedding omitting the last image value $y = f(n - 1)$, matching the Stirling recurrence term for term.
  \item Combining inclusion-exclusion with a self-contained proof of Fermat's Little Theorem gives $p \mid S(p, k)$ for $1 < k < p$, hence $B_p \equiv 2 \pmod{p}$, from which Touchard's congruence $B_{n+p} \equiv B_n + B_{n+1} \pmod{p}$ follows by induction using the Bell recurrence and the binomial shift identity modulo $p$.
\end{itemize}

\section{Combinatorial Preliminaries and Stirling Recurrence}

We define factorials $n!$, binomial coefficients $\binom{n}{k}$ via Pascal's recurrence, falling factorials
\[
x^{\underline{0}} = 1, \qquad x^{\underline{k+1}} = (x \mathbin{\dot{-}} k) \cdot x^{\underline{k}},
\]
and finite inclusive sums $\mathrm{sumTo}(f, m) = \sum_{k=0}^m f(k)$ over $\mathbb{N}$ and $\mathbb{Z}$. Here $x \mathbin{\dot{-}} k$ denotes truncated subtraction on $\mathbb{N}$, so $x^{\underline{k}} = 0$ whenever $k > x$ (\texttt{fallingFact\_eq\_zero\_of\_gt}).

From Pascal's recurrence we prove the factorial identity $\binom{n}{k} k!\,(n - k)! = n!$ for $k \le n$ (\texttt{choose\_mul\_factorial}), which yields the subset-of-a-subset identity
\[
\binom{k}{j}\binom{j}{m} = \binom{k}{m}\binom{k - m}{j - m} \qquad (m \le j \le k)
\]
(\texttt{choose\_mul\_choose\_eq}) and the absorption identity $\binom{n}{k}(n - k) = \binom{n}{k+1}(k + 1)$ (\texttt{choose\_mul\_succ}). Induction on $k$ then establishes
\begin{equation}\label{eq:ff-choose}
x^{\underline{k}} = k!\,\binom{x}{k} \qquad \text{for all } x, k \in \mathbb{N}
\end{equation}
(\texttt{fallingFact\_eq\_factorial\_mul\_choose}). We also prove the binomial theorem over $\mathbb{Z}$ (\texttt{binomial\_int}) and its alternating corollary $\sum_{i=0}^n (-1)^{n-i}\binom{n}{i} = \mathbf{1}_{n=0}$ (\texttt{alternating\_binomial\_sum}).

\begin{definition}[Stirling Numbers of the Second Kind, \texttt{stirling2}]
Define $S : \mathbb{N} \times \mathbb{N} \to \mathbb{N}$ recursively by
\[
S(0, 0) = 1, \qquad S(0, k+1) = 0, \qquad S(n+1, 0) = 0,
\]
\[
S(n+1, k+1) = (k + 1)\,S(n, k + 1) + S(n, k).
\]
\end{definition}

\begin{theorem}[Boundary Values and Positivity]
For all $n, k \in \mathbb{N}$:
\begin{enumerate}
  \item (\texttt{stirling2\_recurrence}) $S(n+1, k+1) = (k + 1)\,S(n, k + 1) + S(n, k)$.
  \item (\texttt{stirling2\_eq\_zero\_of\_gt}) If $k > n$, then $S(n, k) = 0$.
  \item (\texttt{stirling2\_self}) $S(n, n) = 1$.
  \item (\texttt{stirling2\_one}) If $n \ge 1$, then $S(n, 1) = 1$.
  \item (\texttt{stirling2\_two}) If $n \ge 1$, then $S(n, 2) = 2^{n-1} - 1$.
  \item (\texttt{stirling2\_pred}) If $n \ge 1$, then $S(n, n - 1) = \binom{n}{2}$.
  \item (\texttt{stirling2\_pos\_of\_le}) If $1 \le k \le n$, then $S(n, k) \ge 1$.
\end{enumerate}
\end{theorem}

\section{Exact Falling-Factorial Expansion}

The key algebraic identity for falling factorials over $\mathbb{N}$ is
\begin{equation}\label{eq:mul-ff}
x \cdot x^{\underline{k}} = x^{\underline{k+1}} + k\,x^{\underline{k}},
\end{equation}
which holds for all $x, k \in \mathbb{N}$ (\texttt{mul\_fallingFact}): when $k \le x$ it follows from $(x - k) + k = x$, and when $k > x$ both sides vanish since $x^{\underline{k}} = x^{\underline{k+1}} = 0$.

\begin{theorem}[Falling-Factorial Expansion, \texttt{pow\_eq\_sum\_stirling2\_fallingFact}]
For all $x, n \in \mathbb{N}$,
\[
x^n = \sum_{k=0}^n S(n, k)\,x^{\underline{k}}.
\]
\end{theorem}

\begin{proof}
We proceed by induction on $n$. For $n = 0$, both sides equal $1$. For the inductive step, multiply the inductive hypothesis by $x$ and apply~\eqref{eq:mul-ff}:
\begin{align*}
x^{n+1} &= \sum_{k=0}^n S(n, k)\,(x \cdot x^{\underline{k}})
         = \sum_{k=0}^n S(n, k)\,x^{\underline{k+1}} + \sum_{k=0}^n k\,S(n, k)\,x^{\underline{k}}.
\end{align*}
The $k = 0$ term of the second sum vanishes. Re-indexing the remaining terms (using $S(n, n) = S(n+1, n+1) = 1$ for the top term and $S(n+1, 0) = 0$ for the bottom term) and applying the Stirling recurrence yields $\sum_{k=0}^{n+1} S(n+1, k)\,x^{\underline{k}}$.
\end{proof}

\section{Exact Surjection Count}

A function $f : \mathrm{Fin}\ n \to \mathrm{Fin}\ k$ is surjective (\texttt{IsSurjective}) if for every $y \in \mathrm{Fin}\ k$ there exists $x \in \mathrm{Fin}\ n$ with $f(x) = y$. To count surjections directly in pure Lean~4 without \texttt{Fintype}, we define an explicit order-preserving embedding $\mathrm{skipVal}_y : \mathrm{Fin}\ k \to \mathrm{Fin}(k+1)$ omitting $y$ and prove it is injective with image exactly $\mathrm{Fin}(k+1) \setminus \{y\}$.

We then construct a list $\mathrm{surjList}(n, k)$ of functions $\mathrm{Fin}\ n \to \mathrm{Fin}\ k$ by recursion:
\begin{itemize}
  \item $\mathrm{surjList}(0, 0)$ is the singleton containing the empty function, and $\mathrm{surjList}(0, k+1) = \mathrm{surjList}(n+1, 0) = [\,]$.
  \item $\mathrm{surjList}(n+1, k+1)$ ranges over all $y \in \mathrm{Fin}(k+1)$ and appends two disjoint families of functions $f$ with $f(\mathrm{last}) = y$: (i)~extensions of surjections $g \in \mathrm{surjList}(n, k+1)$, and (ii)~extensions of lifted surjections $\mathrm{skipVal}_y \circ h$ for $h \in \mathrm{surjList}(n, k)$.
\end{itemize}

\begin{theorem}[Exact Surjection Enumeration and Count]
For all $n, k \in \mathbb{N}$:
\begin{enumerate}
  \item (\texttt{mem\_surjList\_iff}) $f \in \mathrm{surjList}(n, k) \iff \mathrm{IsSurjective}(f)$.
  \item (\texttt{surjList\_nodup}) $\mathrm{surjList}(n, k)$ has no duplicate elements.
  \item (\texttt{surjection\_count}) $|\mathrm{surjList}(n, k)| = k!\,S(n, k)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Membership follows from the dichotomy on whether the restriction $g = f \circ \mathrm{castSucc}$ is already surjective onto $\mathrm{Fin}(k+1)$ or omits $y = f(\mathrm{last})$, in which case $g$ factors uniquely through $\mathrm{skipVal}_y$ as a surjection $\mathrm{Fin}\ n \to \mathrm{Fin}\ k$. Duplicate-freeness follows because distinct values of $y$ disagree at $\mathrm{last}$, the two families disagree on whether $f \circ \mathrm{castSucc}$ is surjective, and each map is injective. For the length, induction gives
\[
|\mathrm{surjList}(n+1, k+1)| = (k+1)\bigl(|\mathrm{surjList}(n, k+1)| + |\mathrm{surjList}(n, k)|\bigr),
\]
which matches $(k+1)!\,S(n+1, k+1) = (k+1)k!\bigl((k+1)S(n, k+1) + S(n, k)\bigr)$.
\end{proof}

\section{Exact Inclusion-Exclusion Formula}

\begin{theorem}[Inclusion-Exclusion, \texttt{stirling2\_incl\_excl}]
For all $n, k \in \mathbb{N}$, the following identity holds in $\mathbb{Z}$:
\[
k!\,S(n, k) = \sum_{j=0}^k (-1)^{k-j} \binom{k}{j} j^n.
\]
\end{theorem}

\begin{proof}
For every $j \le k$, the falling-factorial expansion together with~\eqref{eq:ff-choose} gives
\[
j^n = \sum_{m=0}^k S(n, m)\,m!\,\binom{j}{m},
\]
since terms with $m > n$ vanish via $S(n, m) = 0$ and terms with $m > k \ge j$ vanish via $\binom{j}{m} = 0$. Substituting this into the right-hand side and swapping the order of summation gives
\[
\sum_{m=0}^k S(n, m)\,m!\, \sum_{j=0}^k (-1)^{k-j} \binom{k}{j}\binom{j}{m}.
\]
For $m < k$, the identity $\binom{k}{j}\binom{j}{m} = \binom{k}{m}\binom{k-m}{j-m}$ rewrites the inner sum as
\[
\binom{k}{m} \sum_{i=0}^{k-m} (-1)^{(k-m)-i}\binom{k-m}{i} = 0.
\]
For $m = k$, only the $j = k$ term survives and equals $1$. Thus the entire sum collapses to $k!\,S(n, k)$.
\end{proof}

\section{Bell Numbers, Recurrence, and Touchard's Congruence}

Define the $n$-th Bell number by $B_n = \sum_{k=0}^n S(n, k)$ (\texttt{bell}).

\begin{lemma}[Column Recurrence, \texttt{stirling2\_col\_sum}]
For all $n, k \in \mathbb{N}$,
\[
S(n+1, k+1) = \sum_{j=0}^n \binom{n}{j} S(j, k).
\]
\end{lemma}

\begin{proof}
By induction on $n$ and $k$. The case $k = 0$ reduces to $S(n+1, 1) = 1 = \binom{n}{0}S(0,0)$. For $(n+1, k+1)$, expand $\binom{n+1}{j+1} = \binom{n}{j} + \binom{n}{j+1}$ and apply the Stirling recurrence to $S(j+1, k+1)$:
\begin{align*}
\sum_{j=0}^{n+1} \binom{n+1}{j} S(j, k+1)
  &= \sum_{j=0}^n \binom{n}{j}\bigl((k+1)S(j, k+1) + S(j, k)\bigr) + \sum_{j=0}^n \binom{n}{j+1} S(j+1, k+1) \\
  &= (k+1)S(n+1, k+2) + S(n+1, k+1) + S(n+1, k+2) \\
  &= (k+2)S(n+1, k+2) + S(n+1, k+1) = S(n+2, k+2). \qedhere
\end{align*}
\end{proof}

\begin{theorem}[Bell Recurrence, \texttt{bell\_succ}]
For all $n \in \mathbb{N}$,
\[
B_{n+1} = \sum_{k=0}^n \binom{n}{k} B_k.
\]
\end{theorem}

\begin{proof}
Using $S(n+1, 0) = 0$, the column recurrence, and summation exchange,
\[
B_{n+1} = \sum_{k=0}^n S(n+1, k+1)
        = \sum_{k=0}^n \sum_{j=0}^n \binom{n}{j} S(j, k)
        = \sum_{j=0}^n \binom{n}{j} \sum_{k=0}^j S(j, k)
        = \sum_{j=0}^n \binom{n}{j} B_j,
\]
where the inner upper limit shrinks from $n$ to $j$ because $S(j, k) = 0$ for $k > j$.
\end{proof}

Applying Pascal's rule to $B_{n+2} = \sum_{k=0}^{n+1}\binom{n+1}{k} B_k$ also yields the shift identity
\begin{equation}\label{eq:bell-shift}
B_{n+2} = B_{n+1} + \sum_{k=0}^n \binom{n}{k} B_{k+1}
\end{equation}
(\texttt{bell\_succ\_succ\_eq}).

Next, we define a natural number $p$ to be prime (\texttt{IsPrime p}) if $p \ge 2$ and every divisor $d \mid p$ satisfies $d = 1$ or $d = p$. Via a self-contained extended Euclidean algorithm (\texttt{extGcd}, \texttt{extGcd\_spec}), we prove Euclid's lemma (\texttt{prime\_dvd\_mul}), the binomial divisibility $p \mid \binom{p}{k}$ for $0 < k < p$ (\texttt{prime\_dvd\_choose}), and Fermat's Little Theorem $j^p \equiv j \pmod{p}$ (\texttt{fermat\_little}).

\begin{theorem}[Prime Divisibility and Bell Congruence]
Let $p$ be prime.
\begin{enumerate}
  \item (\texttt{prime\_dvd\_stirling2}) For all $1 < k < p$, $p \mid S(p, k)$.
  \item (\texttt{bell\_prime\_mod}) $B_p \equiv 2 \pmod{p}$.
  \item (\texttt{touchard\_congruence}) For all $n \in \mathbb{N}$, $B_{n+p} \equiv B_n + B_{n+1} \pmod{p}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Subtract the inclusion-exclusion formula for $S(1, k) = 0$ (since $k > 1$) from that for $S(p, k)$:
\[
k!\,S(p, k) = \sum_{j=0}^k (-1)^{k-j}\binom{k}{j}(j^p - j).
\]
By Fermat's Little Theorem, $p \mid (j^p - j)$ for every $j$, so $p \mid k!\,S(p, k)$. Since $k < p$, Euclid's lemma yields $p \nmid k!$, hence $p \mid S(p, k)$.

(2) Since $S(p, 0) = 0$, $S(p, 1) = 1$, $S(p, p) = 1$, and $p \mid S(p, k)$ for $1 < k < p$, we have $B_p \equiv 1 + 1 = 2 \pmod{p}$.

(3) By induction on $n$ using Pascal's rule and \texttt{prime\_dvd\_choose}, we first prove the shift congruence
\[
\binom{n + p}{j} \equiv \binom{n}{j} + \mathbf{1}_{p \le j}\binom{n}{j - p} \pmod{p}
\]
(\texttt{choose\_add\_prime\_mod}). For Touchard's congruence, the base case $n = 0$ is $B_p \equiv 2 = B_0 + B_1 \pmod{p}$ from (2). For the inductive step, apply \texttt{bell\_succ} to $B_{n+1+p}$ and substitute the shift congruence:
\begin{align*}
B_{n+1+p} &= \sum_{j=0}^{n+p} \binom{n+p}{j} B_j
           \equiv \sum_{j=0}^n \binom{n}{j} B_j + \sum_{m=0}^n \binom{n}{m} B_{m+p} \pmod{p} \\
          &\equiv B_{n+1} + \sum_{m=0}^n \binom{n}{m}(B_m + B_{m+1}) \pmod{p} \\
          &= B_{n+1} + B_{n+1} + \sum_{m=0}^n \binom{n}{m} B_{m+1}
           = B_{n+1} + B_{n+2},
\end{align*}
using the inductive hypothesis on each $m \le n$ and~\eqref{eq:bell-shift} in the final equality.
\end{proof}

\section{Worked Examples and Formal Verification}

The following concrete values are computed directly inside Lean~4 via \texttt{\#eval} and agree with our proved formulas:
\begin{itemize}
  \item $(S(5, 2),\, S(5, 3),\, S(5, 4),\, S(6, 3)) = (15, 25, 10, 90)$. Indeed, $S(5, 2) = 2^4 - 1 = 15$ and $S(5, 4) = \binom{5}{2} = 10$.
  \item $(B_0, B_1, B_2, B_3, B_4, B_5, B_6) = (1, 1, 2, 5, 15, 52, 203)$. For the primes $p = 2, 3, 5$: $B_2 = 2 \equiv 2 \pmod{2}$, $B_3 = 5 \equiv 2 \pmod{3}$, $B_5 = 52 \equiv 2 \pmod{5}$; for Touchard at $(n, p) = (1, 5)$: $B_6 = 203 \equiv 3 \equiv 1 + 2 = B_1 + B_2 \pmod{5}$.
  \item $(|\mathrm{surjList}(4, 2)|,\, |\mathrm{surjList}(4, 3)|,\, |\mathrm{surjList}(5, 3)|) = (14, 36, 150)$, matching $2!\cdot 7 = 14$, $3!\cdot 6 = 36$, and $3!\cdot 25 = 150$.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Summary of formally verified theorems in \texttt{HexagonPapers.Paper34} (Lean~4.37.1, no Mathlib, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}).}
\label{tab:verification}
\begin{tabular}{@{}lll@{}}
\toprule
Theorem Name & Statement & Axioms \\
\midrule
\texttt{stirling2\_recurrence} & $S(n+1,k+1) = (k+1)S(n,k+1)+S(n,k)$ & (none) \\
\texttt{stirling2\_two} & $n \ge 1 \Rightarrow S(n,2) = 2^{n-1}-1$ & standard \\
\texttt{stirling2\_pred} & $n \ge 1 \Rightarrow S(n,n-1) = \binom{n}{2}$ & standard \\
\texttt{pow\_eq\_sum\_stirling2\_fallingFact} & $x^n = \sum_{k=0}^n S(n,k) x^{\underline{k}}$ & standard \\
\texttt{mem\_surjList\_iff} & $f \in \mathrm{surjList}(n,k) \iff \mathrm{IsSurjective}(f)$ & standard \\
\texttt{surjList\_nodup} & $\mathrm{Nodup}(\mathrm{surjList}(n,k))$ & standard \\
\texttt{surjection\_count} & $|\mathrm{surjList}(n,k)| = k!\,S(n,k)$ & standard \\
\texttt{stirling2\_incl\_excl} & $k!\,S(n,k) = \sum_{j=0}^k (-1)^{k-j}\binom{k}{j}j^n$ & standard \\
\texttt{bell\_succ} & $B_{n+1} = \sum_{k=0}^n \binom{n}{k} B_k$ & standard \\
\texttt{prime\_dvd\_stirling2} & $p \text{ prime},\, 1 < k < p \Rightarrow p \mid S(p,k)$ & standard \\
\texttt{bell\_prime\_mod} & $p \text{ prime} \Rightarrow B_p \equiv 2 \pmod{p}$ & standard \\
\texttt{touchard\_congruence} & $p \text{ prime} \Rightarrow B_{n+p} \equiv B_n + B_{n+1} \pmod{p}$ & standard \\
\bottomrule
\end{tabular}
\end{table}

\noindent Here ``standard'' denotes the Lean~4 standard axiom set \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, verified directly with \texttt{\#print axioms}. The standalone Lean~4.37.1 package is provided in \texttt{anc/} and builds cleanly with \texttt{lake build}.


\begin{thebibliography}{9}

\bibitem{stirling1730}
J.~Stirling, \emph{Methodus Differentialis: sive Tractatus de Summatione et Interpolatione Serierum Infinitarum}, London, 1730.

\bibitem{bell1934}
E.~T.~Bell, Exponential polynomials, \emph{Annals of Mathematics} \textbf{35} (1934), no.~2, 258--277.

\bibitem{stanley2011}
R.~P.~Stanley, \emph{Enumerative Combinatorics, Volume~1}, 2nd~ed., Cambridge Studies in Advanced Mathematics, vol.~49, Cambridge University Press, 2011.

\end{thebibliography}
\end{document}